\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{navy}{HTML}{18374A}
\definecolor{teal}{HTML}{006F68}
\definecolor{gray}{HTML}{4A6170}
\definecolor{pale}{HTML}{E8F4F2}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Linear thresholds for maximum queen coverage},
pdfauthor={Gabriel Arellano (project contributor)},pdfsubject={Queen covers. AI-generated proofs. Formalization of the general theorem in Lean 4.},
pdfkeywords={queen graph, maximum coverage, stabilization, parity}}
\newcommand{\focus}[1]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{navy}\sffamily #1}}\endgroup\par\medskip}
\newcommand{\parttitle}[1]{\par\bigskip\noindent{\color{navy}\sffamily\Large\bfseries #1}\par\medskip}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cov}{\operatorname{cov}}
\newcommand{\Opt}{\mathcal O}
\newcommand{\ep}{\varepsilon}
\newcommand{\con}{\mathrm{con}}
\newcommand{\pos}[1]{(#1)_{+}}
\newcommand{\Irr}{\mathcal I}

\newcommand{\repo}{https://github.com/gabrielareto/queens-lab}
\newcommand{\rev}{2078a106500d9fb7b86c787f9bf7c21c63016a33}
\newcommand{\file}[2]{\href{\repo/blob/\rev/#1}{#2}}
\newcommand{\code}[2]{\href{\repo/tree/\rev/#1}{#2}}
\begin{document}
\color{navy}
{\noindent\sffamily\bfseries\fontsize{24.88}{28}\selectfont Linear thresholds for\\maximum queen coverage\par}
\medskip
\noindent{\sffamily\large Gabriel Arellano}\quad{\small\sffamily Project contributor\enspace$\cdot$\enspace
\href{https://orcid.org/0000-0003-3990-5344}{ORCID 0000-0003-3990-5344}\enspace$\cdot$\enspace
\href{https://scholar.google.es/citations?user=aUp3K7wAAAAJ&hl=es}{Google Scholar}}
\par\noindent{\small\sffamily AI-generated arguments, code and text. See \hyperref[credits]{contributions and verification}.}
\medskip

\noindent\textbf{Abstract.}
How large must a square board be before every maximum cover by $q$ queens is
nonattacking? When does the entire family of maximizers stabilize under
enlargement by two? We answer the growth questions of Agrawal, Jahagirdar,
Kant and Larsson \cite[Section 8]{AJKL}. Both least cutoffs have order
$q+t$ even for all placements within $t$ squares of maximum coverage.
A local replacement confines every such queen to a central region. The
resulting bound preserves each exact deficit and gives an eventual gain
of $8q$ cells. A separate median argument gives a criterion for a single
placement to win on consecutive boards. We determine the first appearance
of an isolated queen and give finite certificates for two to four queens.

\focus{Four queens illustrate the distinction. All four winners at side 10 still
win at 11. All four lose at 12. Six different placements start winning
permanently at 11. The whole family stabilizes by parity only from 15.}

\parttitle{Four different events}
\noindent Fix $q\ge2$ distinct squares on an ordinary $n\times n$ board.
The queens may attack one another. Each covers its own cell, its row, column
and both diagonals. The score counts each covered cell once. An optimum
maximizes this score among all $q$-sets. The four thresholds are defined using
feasible sides $n\ge\lceil\sqrt q\rceil$.
\begin{description}
\item[$N_1$] First side from which every optimum is nonattacking.
\item[$N_2$] First side from which the entire optimal family at $n$ always
equals the one at $n+2$.
\item[$N_3$] Last side in the initial interval before an optimum contains a
queen that attacks no other queen.
\item[$N_4^{\con}$] First side from which one fixed placement remains optimal
at every larger integer side. This threshold may be infinite by definition.
\end{description}
\parttitle{Scope of the evidence}
\noindent Theorem~\ref{main} gives the general bounds, proved also in Lean~4.
Theorem~\ref{parity} guarantees a permanent winner for every even $q$.
Proposition~\ref{isolated} gives $N_3$ exactly. Theorem~\ref{finite} uses finite
searches to resolve the small cases, including the conjecture
$N_4^{\con}(4)=11$ with fixed coordinates and ties allowed. The general
bounds require no search. They do not count nonattacking placements.
\medskip

\noindent\small\code{lean}{Lean proofs}\enspace$\cdot$\enspace
\file{results/thresholds/verify.py}{Finite checks}\enspace$\cdot$\enspace
\href{https://arxiv.org/pdf/2508.02545v2\#page=21}{Original questions}\enspace$\cdot$\enspace
\hyperref[credits]{Contributions}\normalsize
\newpage
\section{Boards and thresholds}
For $n\ge1$ use the coordinates of \cite[p.~3]{AJKL},
\[
 B_n=\{-\lfloor(n-1)/2\rfloor,\ldots,\lfloor n/2\rfloor\}^2,\qquad
 \ep_n=\begin{cases}0&\text{if $n$ is odd},\\1&\text{if $n$ is even}.\end{cases}
\]
Set $B_0=\varnothing$. The center of $B_n$ for $n\ge1$ is $c_n=(\ep_n/2,\ep_n/2)$. In particular $B_n\subset B_{n+1}$,
and $B_n$ and $B_{n+2}$ are concentric. Write
$\rho_n(x)=\|x-c_n\|_\infty$ and let $S_n(x)$ be the set of cells covered by $x$. For a configuration $C\subseteq B_n$ of $q$ distinct
queens define
\[
 \cov_n(C)=\left|\bigcup_{x\in C}S_n(x)\right|,\qquad
 U_q(n)=\max_{C\subseteq B_n,\ |C|=q}\cov_n(C).
\]
Throughout, $q\ge2$ and $n\ge n_q:=\lceil\sqrt q\rceil$ unless otherwise
specified. For an integer $t\ge0$, let
\[
 \Opt_q(n,t)=\{C\subseteq B_n: |C|=q,\ U_q(n)-\cov_n(C)\le t\}.
\]
Write $\Opt_q(n)=\Opt_q(n,0)$. Configurations are compared as subsets of
$\Z^2$, without identifying translations, rotations or reflections.

Define $N_1(q,t)$ and $N_2(q,t)$ to be the least integers $s\ge n_q$
such that, for every $n\ge s$, the following respective properties hold.
\begin{enumerate}
\item Every member of $\Opt_q(n,t)$ is nonattacking.
\item $\Opt_q(n,t)=\Opt_q(n+2,t)$.
\end{enumerate}
At $t=0$ write $N_1(q)$ and $N_2(q)$. The use of a minimum matters
when comparing sufficient thresholds with exact values.

\begin{theorem}\label{main}
For integers $q\ge2$, $t\ge0$ put $H=14(q-1)+2+t$ and $h=11(q-1)+2+t$. Then
\[
 q+\lfloor t/3\rfloor+1\le N_1(q,t)\le H+1,\qquad
 N_1(q,t)\le N_2(q,t)\le 3h+1.
\]
In particular, $N_1(q,t)$ and $N_2(q,t)$ are both $\Theta(q+t)$, with
absolute implied constants. For $n\ge3h+1$ the maximum satisfies
$U_q(n+2)=U_q(n)+8q$. For each $0\le j\le t$ the configurations with
coverage exactly $U_q(n)-j$ are unchanged when $n$ increases by two.
\end{theorem}

At $t=0$ the upper bounds are $14q-11$ and $33q-26$. If $M_q(n)$ is the
maximum restricted to nonattacking sets, then $M_q(n)=U_q(n)$ for
$n\ge14q-11$. In particular each fixed column of \cite{Triangle} satisfies
\[
  M_q(n+2)=M_q(n)+8q\qquad (q\ge2,\ n\ge33q-26).
\]
This sufficient bound leaves the starting values on both parities undetermined.

\subsection*{A local bound on coverage}\label{local}
For $x-c_n=(a,b)$ the diagonal lengths are $n-|a-b|$ and $n-|a+b|$.
Since $|a-b|+|a+b|=2\max\{|a|,|b|\}$, the single-queen formula
of \cite[Lemma 6]{AJKL} takes the form
\begin{equation}\label{single}
 |S_n(x)|=4n-3-2\rho_n(x).
\end{equation}
The project originally indexed a cell by its frame number $j$, counted
inward from $1$. As $2\rho_n(x)=n+1-2j$, the identical formula in that notation
is $3n-2+2(j-1)$.

\newpage
\section{Replacing one queen}
The following perimeter count works for arbitrarily spaced rows and columns
\cite[proof of Theorem 4.1]{KD}, \cite[Section 4]{Davies}. It applies in a central
subboard, allowing the queens to lie anywhere on the full board.

\begin{lemma}\label{replace}
If $m$ queens are placed on $B_n$ and $n\ge2m+3$, at least four
uncovered squares $y$ satisfy $2\rho_n(y)\le2m+2$.
\end{lemma}
\begin{proof}
Take the concentric subboard of side $2m+2$ or $2m+3$ according to the
parity of $n$. At least $u=m+2$ of its rows and $u$ of its columns
contain no queen anywhere on their extensions across $B_n$. Choose $u$
of each. The boundary of the rectangle spanned by the resulting grid
contains $4u-4$ grid points. Each of the at most $2m$ occupied diagonals
meets that boundary in at most two points. At least $4u-4-4m=4$
points remain uncovered.
\end{proof}

Define the loss of a $q$-set $C$ by
$D_n(C)=q(4n-3)-\cov_n(C)$. If $m_C(z)$ counts the closed neighborhoods
containing $z$, double counting gives
\begin{equation}\label{loss}
 D_n(C)=\sum_{x\in C}2\rho_n(x)+
 \sum_{z\in B_n}\pos{m_C(z)-1}, \qquad r_+=\max\{r,0\}.
\end{equation}
The distinction between attacks and coverage matters when queens attack
one another. In the notation of \cite[Definitions 1, 2 and 7]{AJKL},
$m_C(z)=a_C(z)+\mathbf 1_C(z)$. Thus $D_n(C)$ equals the loss defined
there plus $|C\cap A(C)|$, the number of queens attacked by another
queen. The two losses agree for nonattacking configurations. For example,
two adjacent queens on $B_2$ cover all four squares, so $D_2=2\cdot5-4=6$.
Their centralized loss is $2$ and their internal loss as defined in
\cite[Definition 2]{AJKL} is $2$. The remaining $2$ comes from the
occupied squares. Equation~\eqref{loss} will be used throughout.

\begin{lemma}\label{geometry}
Suppose $C$ is nonattacking and $\rho_n(x)\le R$ for every $x\in C$.
If $n\ge6R+1$, then $D_{n+2j}(C)=D_n(C)$ for every integer $j\ge0$.
\end{lemma}
\begin{proof}
As in \cite[Lemma 3 and Theorem 13]{AJKL}, it suffices to locate the
intersections of lines belonging to different queens. In centered
coordinates the horizontal and vertical offsets have modulus at most $R$,
and the two diagonal offsets have modulus at most $2R$. An axis-parallel
line and a diagonal therefore meet within radius $3R$. Two nonparallel
diagonals meet within radius $2R$. No lines of different queens coincide.
Consequently every intersection that belongs to the board lattice already
lies in $B_n$. Neither sum in \eqref{loss} changes on enlargement by two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $m=q-1$, $n>H$ and $C\in\Opt_q(n,t)$. Fix $x\in C$ and write $P=C\setminus
\{x\}$. For $z\in B_n\setminus P$ let
$\Delta(z)=\cov_n(P\cup\{z\})-\cov_n(P)$.
By Lemma~\ref{replace} there is a square $y$ uncovered by $P$ with
$2\rho_n(y)\le2m+2$. For each $w\in P$ the sets $S_n(y)$ and $S_n(w)$
have at most twelve points in common. There are four lines through each
queen, no coincident lines, and only twelve nonparallel pairs.
Hence $\Delta(y)\ge 4n-3-(2m+2)-12m$.

Since $\cov_n(C)\ge U_q(n)-t$, replacing $x$ by $y$ can improve the
coverage by at most $t$. Thus
\begin{equation}\label{marginal}
 4n-3-H \le \Delta(y)-t\le\Delta(x)\le4n-3-2\rho_n(x).
\end{equation}
If $x$ attacks a queen of $P$, an entire line through $x$ is already
covered. Each of the other three lines can add at most $n-1$ squares.
This would imply $\Delta(x)\le3(n-1)$, contradicting $n>H$. Moreover
\eqref{marginal} gives $2\rho_n(x)\le H$ for \emph{every} queen.

\newpage
\noindent\textit{Improving the radius.} Now all queens are nonattacking. Place the
origin at $x$ and rotate axes so the longest of the four distances along a
row or column to the boundary points in the positive first direction.
For each other queen $(a,b)$, both shadows contain
\[
 (a,0),\qquad (0,b),\qquad (|b|,b).
\]
The third lies on the board by the choice of direction. Since $a,b\ne0$
the three types are disjoint. The first is indexed by distinct $a$ values
and each other type by distinct $b$ values. Thus
$\Delta(x)\le4n-3-2\rho_n(x)-3m$. Combining this with \eqref{marginal}
gives $2\rho_n(x)\le H-3m=h$.

Fix the parity of $n$. For $n\ge3h+1>H$, all nonattacking $q$-sets within
radius $h/2$ fit on the board. They form a fixed finite list that contains
$\Opt_q(n,t)$, and each has constant loss by Lemma~\ref{geometry}.
Thus the minimum loss and the sets at each excess loss $j=0,\ldots,t$
are independent of $n$ within that parity. This proves the
upper bounds and the assertion about exact deficits.

A configuration remaining within $t$ of optimality on all larger sides of its parity must
be nonattacking by the bound just proved. Thus $N_2(q,t)\ge N_1(q,t)$.

\smallskip\noindent\textit{Forcing an attack.}
Take $b=N_1(q,t)$ and an optimum on $B_b$. Its $q$ distinct first
coordinates span at least $q-1$, so some queen $x$ has
$2\rho_b(x)\ge q-1$. Keep its column and move it to the row of another
queen. This gives a distinct, attacking $q$-set. It must lose more than
$t$ cells. Yet the entire old column remains covered, as do the $m$
crossings on the old row and the $m$ off both axes from the argument
above. Rotating back may exchange the two axes but leaves $m$ crossings
on each. These $b+2m$ cells are distinct. Only the old shadow can lose
cells, so
\[
 t < \text{loss of coverage}\le 4b-3-m-(b+2m)=3(b-q).
\]
Integrality yields $b\ge q+\lfloor t/3\rfloor+1$.
\end{proof}

\section{Optimal configurations across the two parities}\label{cross}
Let $\mathcal F_\ep$ and $L_\ep$ denote the eventual family of optimal
configurations and the eventual minimum loss when $\ep_n=\ep$.
Thus $\ep=0$ corresponds to odd boards. Following the question in
\cite[Section 8]{AJKL}, define
\[
 N_4^{\con}(q)=\min\left\{s\ge n_q:
       \bigcap_{n\ge s}\Opt_q(n)\ne\varnothing\right\},
 \qquad \min\varnothing=+\infty .
\]
Fixing coordinates is essential here. Stabilization on even and odd boards
separately allows two different witnesses. The definition above requires
a single set of integer coordinates to remain optimal on
\emph{consecutive} boards. It is finite exactly when
$\mathcal F_0\cap\mathcal F_1\ne\varnothing$, in which case
$N_4^{\con}(q)\le N_2(q)$.

\begin{theorem}\label{parity}
If $q$ is even, then $L_0=L_1$ and every translation class represented in
$\mathcal F_0\cup\mathcal F_1$ has a representative in
$\mathcal F_0\cap\mathcal F_1$. In particular $N_4^{\con}(q)$ is finite.

If $q$ is odd, then $|L_0-L_1|\le1$. The two families are disjoint if
$L_0=L_1$. Otherwise the family with smaller loss is contained in the
other family. Thus $N_4^{\con}(q)$ is finite exactly when $|L_0-L_1|=1$.
\end{theorem}

For example, the eventual minimum losses for three queens are $35$ on
odd boards and $34$ on even boards (Section~\ref{small}). It follows
that each of the eight eventual optima on even boards is also optimal
on all sufficiently large odd boards.

\newpage
\begin{proof}
Fix a nonattacking set $C=\{(x_i,y_i):1\le i\le q\}$ in $\Z^2$.
The $d_i=x_i-y_i$ are pairwise distinct, as are the $s_i=x_i+y_i$.
The eventual overlap sum in \eqref{loss} is a finite integer $\Irr(C)$
unchanged by any integer translation. Indeed, all lattice intersections
are eventually present and are translated together. Put
\[
 f(a)=\sum_i|d_i-a|,\qquad g(b)=\sum_i|s_i-b|.
\]
For the translate $C-(u,v)$, set $a=u-v$ and $b=u+v$.
The possible pairs are precisely the integers $a,b$ of the same parity.
By \eqref{single} and \eqref{loss}, the eventual loss on boards of type
$\ep$ is
\begin{equation}\label{med}
 \Irr(C)+f(a)+g(b+\ep),\qquad a\equiv b\pmod 2.
\end{equation}
This separates the two diagonal directions, leaving only a parity
constraint on their offsets. Every fixed translate fits on all sufficiently
large boards. Thus, for
each type, minimizing \eqref{med} over translation classes and their
representatives gives exactly $L_\ep$. Attainment follows from
Theorem~\ref{main}.

If $q$ is even, each of $f,g$ is minimized on the interval between its
two middle observations. Both intervals contain two consecutive integers.
Choose $b,b+1$ in the minimizing interval of $g$ and choose a minimizing
$a$ of the same parity as $b$. This translation attains the unrestricted
minimum for both types. The class minima therefore agree, and every
class attaining the global minimum contains a common optimum.

If $q$ is odd, let $d,s$ be the unique medians. Exactly one type $\ep$
allows $a=d$ and $b=s-\ep$ with the required parity. For the other type
the minimum is exactly one greater. It must increase by at least one by
integrality and uniqueness, and moving the argument of $g$ by one in
either direction raises $g$ by exactly one, since the $s_i$ are distinct.
In particular, the same translate realizes both class minima. Taking
minima over classes yields $|L_0-L_1|\le1$.

For a fixed translate, the difference between the two eventual losses is
$g(b+1)-g(b)$, a sum of $q$ terms equal to $1$ or $-1$. It cannot vanish
when $q$ is odd. If $L_0=L_1$, there is therefore no common optimum.
Otherwise any optimum of the cheaper type must attain the unrestricted
class minimum, since the alternative would give a still smaller loss for
the other type. Its median translation costs exactly one more for the
other type and hence attains that type's optimum as well.
\end{proof}

\subsection{The first optimum with an isolated queen}
Call a queen isolated if it attacks no other queen of the configuration.
Write $N_3(q)$ for the last side length in the initial interval of feasible
boards on which no optimum has an isolated queen. Equivalently, $N_3(q)+1$
is the first side length admitting such an optimum. This interpretation
of \cite[Section 8]{AJKL} makes no assumption about later monotonicity.

\begin{proposition}\label{isolated}
For $q\ge2$,
\[
 N_3(q)=\left\lceil\frac{3+\sqrt{4q-3}}{2}\right\rceil-1 .
\]
\end{proposition}

\newpage
\begin{proof}
The following construction extends the example suggested for $q=50$ in
\cite[p.~21]{AJKL}. The smallest closed neighborhood has $3n-2$
squares, by \eqref{single}. An isolated queen requires
$q\le1+(n-1)(n-2)$. The least feasible $n$ satisfying this inequality is
$n_0=\lceil(3+\sqrt{4q-3})/2\rceil$.

For $q\ge3$ the bounds are $3\le n_0\le q$, as is seen by testing $n=q$.
Place a queen in a corner. In each remaining row place a queen on one of
the $n_0-2$ squares outside the corner queen's closed neighborhood.
Place the remaining $q-n_0$ queens on distinct unused squares outside
that neighborhood. The inequality defining $n_0$ guarantees enough
space. Every row is occupied, so this configuration is optimal and the
corner queen is isolated. For $q=2$ use $(-1,-1)$ and $(0,1)$ on $B_3$. They do not attack one another and cover all nine cells.
\end{proof}
For $r=N_3(q)$ we have $(r-1)(r-2)<q-1\le r(r-1)$.
Equivalently, $r-1$ is the nearest integer to $\sqrt{q-1}$, by squaring
the half-integer endpoints and using integrality. Thus
$N_3(q)=1+\mathrm{A000194}(q-1)$ \cite{Round}. In particular $N_3(50)=8$.

\section{Certifying the small cases}\label{small}
For each feasible $n$ let $\ell_q(n)=q(4n-3)-U_q(n)$ and put
$\ell_0(n)=0$. Include $q=1$. For fixed $C\subseteq B_n$,
\begin{equation}\label{mono}
 D_{n+2}(C)\ge D_n(C).
\end{equation}
Indeed, by \eqref{single} each closed neighborhood gains eight squares,
so their union gains at most $8q$. For $n\ge2$, if $C$ meets the
outermost frame $B_n\setminus B_{n-2}$, deleting a queen on that frame and applying
\eqref{single} yields
\begin{equation}\label{edge}
 D_n(C)\ge n-1+\ell_{q-1}(n).
\end{equation}

\begin{lemma}\label{cert}
Let $b\ge\lceil\sqrt q\rceil$ and suppose $\ell_{q-1}(n)$ is constant
for $n=b,b+2,\ldots$. Suppose also that
\[
 b+1+\ell_{q-1}(b)>\ell_q(b),
\]
and every $C\in\Opt_q(b)$ is nonattacking and satisfies
$D_{3b-2}(C)=D_b(C)$. Then $\ell_q(n)$ and $\Opt_q(n)$ are constant
for $n=b,b+2,\ldots$.
\end{lemma}
\begin{proof}
All queens on $B_b$ have radius at most $(b-1)/2$. Lemma~\ref{geometry}
therefore applies at $3b-2$, which has the same parity as $b$.
By \eqref{mono}, equality of the two losses guarantees that each old
optimum retains its loss forever. An old nonoptimum cannot improve its
loss. Every new configuration on $B_{b+2}$ touches the outermost frame,
so \eqref{edge} and the strict inequality rule out a tie or improvement.
The same reasoning applies inductively at every subsequent step.
\end{proof}

\begin{theorem}\label{finite}
The least thresholds for $2\le q\le4$ are given in Table~\ref{tab}.
In particular, $N_4^{\con}(4)=11$.
\end{theorem}
\begin{table}[ht]
\centering
\begin{tabular}{cccccccc}
\toprule
$q$ & $N_1$ & $N_2$ & $N_3$ & $N_4^{\con}$ & $|\mathcal F_0|$ &
$|\mathcal F_1|$ & $\left|\bigcap_{n\ge N_4^{\con}}\Opt_q(n)\right|$\\
\midrule
2 & 9 & 10 & 2 & 8 &16&16&10\\
3 & 8 & 12 & 2 & 10 &32&8&8\\
4 & 10 & 15 & 3 & 11 &8&10&6\\
\bottomrule
\end{tabular}
\caption{Thresholds and family sizes. The subscripts $0,1$ correspond to
odd and even board sizes, respectively.}\label{tab}
\end{table}

\newpage
\begin{proof}[Computer-assisted proof]
For each $q=1,\ldots,4$, enumerate all optimal configurations on
successive feasible boards until Lemma~\ref{cert} applies for both
parities. The first certified bases and their minimum losses are
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{odd side}}&
 \multicolumn{2}{c}{\text{even side}}\\
 q& b & \ell_q(b) & b & \ell_q(b)\\ \hline
 1& 1&0& 2&1\\
 2&15&14&14&14\\
 3&21&35&20&34\\
 4&25&60&26&60
\end{array}
\]
Here is the enumeration rule. For a partial placement $P$ of loss $L$,
order the remaining candidate squares by increasing incremental loss
\[
 d_P(x)=4n-3-\left|S_n(x)\setminus\bigcup_{z\in P}S_n(z)\right|,
\]
breaking ties lexicographically. If $r$ queens remain, branch on the
first square $x$ of the completion in this order, retaining only later
candidates in that branch. Recompute the order at each node. Each
completion has a unique first square. Since incremental losses can
only increase as $P$ grows, the sum of the $r$ least incremental losses
in the suffix starting at $x$ is a lower bound for the additional loss.
If a later candidate $y$ is also used, $(r-1)d_P(x)+d_P(y)$ is another
lower bound. Discard a branch or candidate only if $L$ plus the relevant
bound strictly exceeds the best loss so far, or too few candidates remain.

For $q=2,3,4$ the last boards with an attacking optimum have sides
$8,7,9$, with $4,20,8$ attacking optima, respectively.
The last $n$ for which $\Opt_q(n)\ne\Opt_q(n+2)$ are $9,11,14$.
Starting with the intersection of the two certified families, intersect
successively with the optimal families in descending order of side length.
The last column of Table~\ref{tab} gives the sizes just before these
intersections become empty. Proposition~\ref{isolated} supplies $N_3$.
\end{proof}

The $N_2$ values and limiting family sizes agree with the computations
in \cite[pp.~8, 14--15]{AJKL}. The first two least $N_1$ values are one
below the respective sufficient thresholds $10$ and $9$ reported there.
For $q=2$, $N_4^{\con}<N_1$ because a persistent optimum can tie an
attacking optimum. On side 8 the attacking pair $(0,0),(0,1)$ and the
persistent pair $(-1,-1),(0,1)$ both score 44.
For $q=4$, one witness to the conjecture in
\cite[Section 8]{AJKL} is $\{(-2,0),(-1,2),(0,-1),(1,1)\}$. It covers
$16n-72$ squares for every $n\ge11$. On $B_{10}$ it covers $88$ of the
$92$ squares attainable at the optimum.

\smallskip\noindent\textbf{Why the starting side matters.}
All four optimizers at 10 remain optimal at 11, yet the six members of
$\mathcal F_0\cap\mathcal F_1$ all score 88 at 10. Thus agreement on
two consecutive boards does not certify persistence.

\smallskip\noindent\textbf{Reproducibility.}
The \file{results/thresholds/covers.py}{public repository} includes the enumeration program, the certified
families and the tables. A separate C++ program checks every subset
without pruning for $2\le q\le4$ and $2\le n\le16$. The complete
families agree in all 45 comparisons. Only Theorem~\ref{finite} uses
computer enumeration.

The two programs use different enumeration strategies, but both were
generated in the same AI-assisted project. Agreement checks the outputs
of the implementations. It does not establish independent human
verification of the proof.

\newpage
\section{A second certificate for the four-queen question}
John King described the knight pattern beyond side 10 in the examples
of \cite{King}. That sequence concerns \emph{independent} queens. Here
attacking sets compete as well. This second check of $N_4^{\con}(4)=11$
does not read the optimal families used for Table~\ref{tab}. Put
\[
 W=\{(-2,0),\,(-1,2),\,(0,-1),\,(1,1)\}.
\]
\begin{center}
\begin{tabular}{rcc}
\toprule
Side & Score of each side-10 winner & Score of $W$\\
\midrule
10&92&88\\11&104&104\\12&116&120\\
\bottomrule
\end{tabular}
\end{center}
\textbf{Earliest start.} Direct inspection of all $\binom{100}{4}=3{,}921{,}225$
sets on $B_{10}$ finds just four scoring at least 92. The table excludes
every start at or before 10. For $W$, axis offsets have modulus at most
two and diagonal offsets at most three in the fixed coordinates. No
lines coincide and all lattice intersections fit in $[-5,5]^2$.
Thus the scores at 11 and 12 imply $\cov_n(W)=16n-72$ for all $n\ge11$.

\textbf{Independent competitors.} Write $e=n\bmod 2$ and let
\[
 (P_1,P_2,P_3,P_4)=(4n-3,\ 8n-20,\ 12n-43-e,\ 16n-72).
\]
The check bounds $U_2,U_3$ by $P_2,P_3$ at sides 15 and 16 and $U_4$ by
$P_4$ at every side 11 through 16. For $n\ge17$, propagate the bounds
$M_j(n)\le P_j(n)$ in increasing order $j=2,3,4$ via
\[
 M_j(n)\le\max\{M_j(n-2)+8j,\ M_{j-1}(n)+3n-3j+1\}.
\]
With an empty outer frame use \eqref{mono}. Otherwise delete an edge
queen. Its $3n-2$ cells include at least $3(j-1)$ shared cells by the
three crossings on page~4, choosing the positive first direction
perpendicular to the edge, inwards. The first branch preserves $P_j$.
The margins over the second are $n-12,n-15-e,n-18+e$, all nonnegative.

\textbf{Attacking competitors.} For sides 17 through 24 test only sets
containing an attacking pair. For $n\ge25$ delete one of any attacking
pair and apply the shared-line estimate in the proof of Theorem~\ref{main}.
Then $U_j(n)\le\max\{M_j(n),U_{j-1}(n)+3(n-1)\}$. The three margins over
the second bound are $n-14,n-20-e,n-26+e$, again nonnegative. Starting
with $U_1\le P_1$ proves $U_4(n)=M_4(n)=16n-72$ for $n\ge11$.

\textbf{Finite checks.} The \file{results/thresholds/check_four_queens.py}{second checker}
starts with every allowed pair. It discards a candidate third square only
if its gain plus the largest single gain cannot exceed the remaining target.
Every surviving pair of additional squares is tested by its actual union.
Every attacking placement has an attacking starting pair. Lowering the
test bounds to 75 at side 9 (attacks required) and 103 at side 11
(unrestricted) must produce counterexamples. Both controls did.

\newpage
\section{Verification and scope}
\noindent\textbf{The general theorem.} The \file{lean/Specification.lean}{formal specification}
uses an injection from the labels $0,\ldots,q-1$ into $B_n$. Every
$q$-set admits such a labelling. Relabelling preserves the predicates
and the covered cells. A score of $v$ means that a list without repetition
of length $v$ contains exactly the on-board cells aligned with at least
one queen, including occupied cells. The cutoffs require feasibility and
compare all placements in the same integer coordinates.

In the proof, twice the radius is integral. A direct count of eight fresh
cells per queen replaces the loss comparison in Lemma~\ref{geometry}.
Both boards are constrained by the replacement argument. A new
near-optimum on the larger board therefore fits the smaller one. This
reverse inclusion is essential to equality of the families.

\begin{center}
\begin{tabular}{@{}lp{0.62\linewidth}@{}}
\toprule
\textsf{Lean declaration} & \textsf{Statement checked}\\
\midrule
\texttt{Verified.bounds} & Existence, leastness and all inequalities of Theorem~\ref{main}.\\
\texttt{Verified.deficits} & Existence and increment of both unrestricted maxima and equality at every exact deficit through $t$.\\
\texttt{Verified.columns} & Existence and increment of the independent maxima from $33q-26$.\\
\bottomrule
\end{tabular}
\end{center}

\textbf{Reproduction.} In \href{\repo/tree/\rev/lean}{Queens Lab \texttt{2078a106500d}, directory \texttt{lean/}},
use Lean 4.37.1 and its standard library. Run the following commands
on a host supporting the comparator.
\begin{quote}\ttfamily\small
lake build\\
lake env lean Axioms.lean\\
lake env leanchecker -{}-verbose Targets\\
lake comparator -{}-paranoid
\end{quote}
The proofs use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The three deliberate proof holes in the challenge specify the questions for
the comparator. None enters the solution. Kernel replay and all six comparator
checks passed locally. Lake's additional sandbox could not start here,
so comparison used a clean local copy without that layer. Statement
design and solution share AI provenance. The other results and the
computer searches have no Lean certification.

In \file{results/thresholds/verify.py}{\texttt{results/thresholds/}}, use Python 3.10 or later
with assertions enabled and a C++17 compiler. Run \texttt{python3 verify.py -{}-full},
\texttt{python3 check\_four\_queens.py} and \texttt{python3 check\_transitions.py}.
The searches have fixed depth at most four and side at most 26.
The candidate count $\binom{n^2}{q}$ gives no uniform efficient algorithm
as $q$ grows. The optional arithmetic script \texttt{check\_core.py}
uses \texttt{libz3.so.4}.

\textbf{Boundary checks.} For two queens, 8 of 28 winners on $B_3$ have an
isolated queen, versus 0 of 12 on $B_4$. First appearance need not persist.
For six queens the examples in \cite[p.~16]{AJKL} score 346 at side 21.
The independent set
$\{(-10,10),(-1,0),(0,-2),(1,1),(2,-1),(3,2)\}$ covers 347
(\file{results/six-queens/check_witness.py}{direct check}).
This score already appears in \cite[item 216]{Triangle}. The witness
excludes optimality of the 346 examples there. We do not classify all
stable sets for five through nine queens here.

\newpage
\phantomsection\label{credits}
\parttitle{Contributions, AI use and limits of verification}
\noindent\textbf{Gabriel Arellano.} Arellano initiated and directed a project on
counting nonattacking queens. In his earlier R work he indexed the board by
concentric frames, calculated the shadow of a queen on frame $j$ as
$3n-2+2(j-1)$ and studied unions of several such shadows. This is the
frame form of \eqref{single}, also implicit in the geometry
of \cite{AJKL}. His experiment with sampling cells with replacement
motivated the broader investigation. It supplies no assumption in these
proofs. He required explicit treatment of search costs, asked that the
earlier threshold arguments be recovered and reconciled with subsequent
work, and chose the general theorem for formal verification.

\textbf{AI development.} OpenAI's ChatGPT connected the project to the
questions in \cite{AJKL}, developed the proof arguments, generated the
programs and wrote the text. The 21 December 2026 project draft contained
the central replacement estimate, the diagonal median argument, the
isolation construction and the finite certificate. On 26 December, applying
three guaranteed crossings to an interior queen reduced the sufficient
stabilization bound from $42q-35$ to $33q-26$ at $t=0$. Formalization
also led to the forced-attack argument, improving the earlier lower
bound $\max\{q,\lfloor t/4\rfloor+1\}$ to $q+\lfloor t/3\rfloor+1$.

\textbf{Checks and attribution.} ChatGPT agents produced the Lean statements
and proofs, reran the searches, compared all maximizing sets on 45 small
instances, checked translation costs on 2,598 placements and tested the
separate four-queen certificate. These checks share project provenance.
The perimeter method appears in earlier work \cite{KD,Davies}. King
recorded the four-queen pattern \cite{King}. We make no claim of historical priority. No independent human verification of the proofs or
human assessment of the complete formal specification is documented.
Arellano is the project contact. Historical model versions, compute use
and cost are incompletely recorded.

\end{document}